\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,enumitem,booktabs,fancyhdr,xcolor,tikz,needspace}
\usepackage{xurl}
\definecolor{ink}{HTML}{183A52}
\definecolor{link}{HTML}{145C70}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
 pdfauthor={Yunpeng Li},
 pdfsubject={Fair division of indivisible goods with individual utility guarantees},
 pdfkeywords={EFX, fair division, indivisible goods, matching, tiered rankings},
 pdftitle={Extending EFX Allocations by Four Universally Small Goods}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\usetikzlibrary{arrows.meta,calc}
\newcommand{\wits}{E}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries\color{ink}Extending EFX Allocations by Four\\[3pt]
Universally Small Goods\par}
\vspace{9pt}
{\large Yunpeng Li\par}
\smallskip
{\small December 2026\par}
\end{center}
\begin{abstract}
Consider a complete allocation that is envy-free up to any good (EFX).
Suppose at most four new goods arrive and every agent weakly prefers
each original good to each new good. For any number of agents with
nonnegative additive valuations, we prove that all the new goods can
be allocated while preserving EFX\@. The original bundles may change
hands, but each remains
intact and no agent loses utility. For monotone cancelable valuations,
we give a polynomial-time algorithm for finding a complete EFX allocation
when agents share a tiered ranking with at most four goods per tier.
\end{abstract}

\section{Introduction}

We study the fair division of a finite set $U$ of indivisible goods
among $n\ge 1$ agents. Each agent $i\in N=\{1,\ldots,n\}$ has a valuation
$v_i:2^U\to\mathbb{R}_{\geq 0}$. We first consider additive valuations,
so $v_i(S)=\sum_{g\in S}v_i(g)$ for every $S\subseteq U$, where
$v_i(g)=v_i(\{g\})$.

An \emph{allocation} $X=(X_1,\ldots,X_n)$ assigns pairwise disjoint
bundles $X_i\subseteq U$ to the agents. It is \emph{complete} if
$\bigcup_{i\in N}X_i=U$ and \emph{partial} otherwise. Agent $i$ receives
utility $v_i(X_i)$ and \emph{envies} agent $j$ if $v_i(X_i)<v_i(X_j)$.
An allocation is \emph{envy-free} if no agent envies another. A complete
envy-free allocation need not exist when goods are indivisible~\cite{PR,Charity}.

\paragraph{Envy-freeness up to any good.}
Suppose agent $i$ envies agent $j$. Under envy-freeness up to one
good (EF1), removing \emph{some} good from $X_j$ eliminates this envy.
Under envy-freeness up to any good (EFX), removing \emph{any} one good
from $X_j$ eliminates it~\cite{PR,Charity}. Formally, $X$ is EFX if
\[
 v_i(X_i)\ge v_i(X_j\setminus\{g\})
 \qquad\text{for all }i,j\in N\text{ and all }g\in X_j .
\]
Caragiannis et al.~\cite[Definition~4.5]{MNW} required $v_i(g)>0$.
Following Plaut and Roughgarden~\cite[Definition~2.3]{PR}, we also
include goods with $v_i(g)=0$.

\paragraph{Existence and extension.}
Does every instance with additive valuations admit a complete EFX
allocation? Given a partial EFX allocation $X$, can we find a complete
EFX allocation $Y$ with $v_i(Y_i)\ge v_i(X_i)$ for every $i$?

For three agents with additive valuations, Ray Chaudhury, Garg, and
Mehlhorn~\cite{CGM} proved that a complete EFX allocation always exists. They also
constructed a partial EFX allocation $X$ for which every complete EFX
allocation $Y$ satisfies
\[
             \prod_{i=1}^3 v_i(Y_i) < \prod_{i=1}^3 v_i(X_i).
\]
Thus at least one agent loses utility even if the original goods can
be redistributed freely.

We ask what can be guaranteed when every agent weakly prefers
each allocated good to each unallocated good and the original bundles
must remain intact.

\clearpage
\paragraph{Extending a given allocation.}
Write $U=M\sqcup G$, where $M$ is the set of old goods and
$G$ consists of $k$ new goods. We are given a complete EFX allocation
$A=(A_1,\ldots,A_n)$ of $M$, leaving $G$ unallocated. We call the goods in $G$
\emph{universally small} relative to $M$ if
\[
 v_i(g)\le v_i(h)
 \qquad\text{for all }i\in N,\ g\in G,\ h\in M .
\]
Agents may disagree on the order of the new goods. For which values of
$k$ does every such instance admit a complete allocation $B$ of $M\cup G$
satisfying the following three conditions?
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item \emph{Intact bundles.} There is a permutation $p$ of $N$ such that
$B_i\cap M=A_{p(i)}$ for every $i$. Thus old bundles may change hands.
\item \emph{Individual rationality.} For every agent $i$,
$v_i(B_i)\ge v_i(A_i)$, even when $p(i)\ne i$.
\item \emph{EFX.} For every $i,j\in N$ and every $g\in B_j$,
$v_i(B_i)\ge v_i(B_j\setminus\{g\})$, whether $g$ is old or new.
\end{enumerate}

\begin{theorem}[Extension by four goods]\label{thm:physical}
Let $A$ be a complete EFX allocation of $M$ among any number of agents
with nonnegative additive valuations. If $G$ consists of at most four
universally small goods relative to $M$, then there exist a permutation
$p$ of the agents and a partition $G=S_1\sqcup\cdots\sqcup S_n$ into
possibly empty parts such that the allocation $B$ given by
\[
 B_i=A_{p(i)}\cup S_i\qquad(i\in N)
\]
is complete and EFX and satisfies $v_i(B_i)\ge v_i(A_i)$ for every $i$.
\end{theorem}

\paragraph{Earlier extensions.}
A single universally small good can be assigned to an unenvied bundle
after eliminating envy cycles~\cite[Section~6]{PR}. Repeating this
step can fail because some agent may value the second new good more
than the first. The AFTD project~\cite{AFTD} proved the two-good
case and asked about larger sets. MathProofs~\cite[Sections~1--4]{MathProofsThree}
also proves Theorem~\ref{thm:three} for three new goods and derives
its EFX consequences using a similar matching argument.
Several new goods may need to go to one
agent~\cite{AFTDdistinct}. The guarantee in (ii) concerns the original
utilities. Section~\ref{sec:example} shows why gains made along the way
can be lost~\cite{AFTDobs}.

For four agents with additive valuations, Nara3544~\cite{NaraBottom} reports a
computer-assisted proof for up to four new goods. Three agents must
regard all the new goods as small. The fourth may rank them freely
and does not envy any other agent who receives a new good, even
before a deletion. Theorem~\ref{thm:physical} requires smallness for
all agents and allows arbitrary $n$.

\paragraph{Common tiers.}
Suppose the goods can be grouped into ordered tiers. All agents weakly
prefer every good in an earlier tier to every good in a later tier,
but their rankings within a tier may differ. Starting with empty
bundles, we can allocate one tier at a time. For cancelable valuations,
Markakis and Santorinaios~\cite[Section~4]{MS2023} proved exact EFX
for tiers of size at most three. Corollary~\ref{cor:cancel} extends
this result to size four, a case proposed in~\cite[Chapter~7]{Santorineos2022}.

\paragraph{Preserving utilities.}
With at most four new goods, counting each old bundle as one good
gives at most $n+4$ goods. Bratby~\cite{Bratby} proved EFX existence
for $n+4$ goods under additive valuations. Cui, Wang, and Wei~\cite{CWW}
proved it for at most $n+4$ goods under monotone valuations. Neither
result guarantees (ii) for a given $A$ (Section~\ref{sec:separation}).
Other completion results allow arbitrarily many new goods under
restrictions on the valuations. The Solved Conjectures project~\cite{Layers}
assumes an additive value matrix of rank at most two and small additions
whose nonzero value vectors lie on at most two rays. Wu and
Peng~\cite{WuPeng} treat at most three collinear agent types on a
rank-two valuation line.

\clearpage
\section{Assigning the original bundles and the new goods}\label{sec:model}

Because the original bundles must stay intact, we can choose which new
goods to add to each bundle before choosing its owner. Think of the
original bundles as the columns of a table. Column $c$ represents $A_c$,
even if $A_c$ is empty. Agent $i$ values column $c$ together with a set
$S$ of new goods at
\[
                  W_i(c,S)=v_i(A_c\cup S).
\]
We formulate the assignment problem below. Its key simplification is
that we only need to check deletions of \emph{new} goods.

\paragraph{The assignment problem.}
Let $N=\{1,\ldots,n\}$ index both the agents and the columns, and let
$G$ consist of $k$ new goods. Call $(c,S)$ a \emph{package} and call
the column \emph{bare} if $S=\varnothing$. For each $i,c\in N$, the
values $W_i(c,S)$ may be arbitrary real numbers subject to monotonicity,
\[
      S\subseteq T\subseteq G\quad\Longrightarrow\quad
      W_i(c,S)\le W_i(c,T).
\]
Agent $i$ has a fixed utility lower bound $d_i\in\mathbb R$. We number
the columns by their initial owners and assume that the initial
assignment meets these bounds, so $W_i(i,\varnothing)\ge d_i$ for all $i$.

An assignment gives agent $i$ the package $(p(i),S_i)$, where $p$ is
a permutation of $N$ and the sets $S_i\subseteq G$ are pairwise disjoint.
It is \emph{complete} if $\bigcup_i S_i=G$ and \emph{partial} otherwise.
It is \emph{valid} if
\begin{equation}\label{eq:valid}
\begin{aligned}
 W_i(p(i),S_i)&\ge d_i &&(i\in N),\\
 W_i(p(i),S_i)&\ge W_i(p(j),S_j\setminus\{g\})
                         &&(i,j\in N,\ g\in S_j).
\end{aligned}
\end{equation}
The first inequality applies to every agent. The second gives no
condition on a bare column because there is no new good to remove.

\begin{theorem}[Assignment of at most four new goods]\label{thm:four}
If $k\le4$, a complete valid assignment exists.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:physical} assuming Theorem~\ref{thm:four}]
Take $W_i(c,S)=v_i(A_c\cup S)$ and $d_i=v_i(A_i)$. Set
$B_i=A_{p(i)}\cup S_i$ using a complete valid assignment.
By~\eqref{eq:valid}, $v_i(B_i)\ge v_i(A_i)$ and the EFX inequalities
hold for every new good. Fix an old good $h\in A_{p(j)}$.

If $S_j=\varnothing$, the original allocation is EFX, so
\[
 v_i(B_j\setminus\{h\})=v_i(A_{p(j)}\setminus\{h\})
                  \le v_i(A_i)\le v_i(B_i).
\]
If $S_j\ne\varnothing$, take any $g\in S_j$. Since $v_i(h)\ge v_i(g)$,
additivity gives
\[
 v_i(B_j\setminus\{h\})=v_i(B_j)-v_i(h)
       \le v_i(B_j)-v_i(g)=v_i(B_j\setminus\{g\})\le v_i(B_i).
\]
Thus the EFX inequalities also hold for every old good.
\end{proof}

\paragraph{The converse for additive values.}
Suppose $W_i(c,S)=w_{ic}+\sum_{g\in S} b_{ig}$, where $w_{ic}\in\mathbb R$
and $b_{ig}\ge0$. Represent column $c$ by a single old good worth
$K+w_{ic}$ to agent $i$. Choose $K$ large enough that all these values
are positive and exceed every $b_{ig}$. Give agent $i$ good $i$.
This allocation is EFX because all bundles are singletons. Applying
Theorem~\ref{thm:physical} and subtracting $K$ from both sides of its
utility and new-good deletion inequalities gives~\eqref{eq:valid},
since $w_{ii}\ge d_i$. Thus the two theorems are equivalent in the
additive case. Theorem~\ref{thm:four} also allows a general monotone
dependence on $S$.

\subsection{Why the original utility bounds matter}\label{sec:example}

Can we first maximize total utility with some of the new goods and
then preserve everyone's gains while allocating the rest?
The following example of AFTD~\cite{AFTDobs} shows why this can fail.

Four agents initially hold one pair of goods each. The entry $w_{ic}$
is agent $i$'s value for pair $c$. The columns of $b$ give the values
of three new goods $x,y,z$, respectively.
\[
 w=\begin{pmatrix}
 800&586&899&570\\
 1176&1600&1144&2024\\
 568&748&800&784\\
 701&570&554&800
 \end{pmatrix},
 \qquad
 b=\begin{pmatrix}
 83&115&2\\
 4&392&4\\
 34&2&164\\
 2&83&115
 \end{pmatrix}.
\]
For each agent $i$, the two goods in pair $c$ have values
$\lfloor w_{ic}/2\rfloor$ and $\lceil w_{ic}/2\rceil$. Directly from the tables,
\[
  \max_{g\in G}b_{ig}\le\lfloor w_{ic}/2\rfloor
       \le\lceil w_{ic}/2\rceil\le w_{ii}=d_i .
\]
The first inequality makes the new goods universally small. The last
ensures EFX after removing either good from any original pair.

\begin{center}
\small
\begin{tabular}{@{}lccccr@{}}
\toprule
New goods assigned & Agent 1 & Agent 2 & Agent 3 & Agent 4 & Sum\\
\midrule
None &800&1600&800&800&4000\\
$x$ to 1, $y$ to 2 &883&1992&800&800&4475\\
$x,y$ to 1, $z$ to 2 &998&1604&800&800&4202\\
\bottomrule
\end{tabular}
\end{center}
In each row, agent $i$ keeps pair $i$. The middle row maximizes total
utility with at most two new goods. The last row is a valid completion,
but agent 2 loses part of the gain from the middle row. We will show that
\emph{every} valid completion leaves some agent worse off than in the middle row.

\paragraph{Why the original pairs cannot change hands.}
Agent $i$ can receive column $c$ only if its value with all three new
goods meets her lower bound, that is, $w_{ic}+\sum_{g\in G} b_{ig}\ge d_i$. Hence
\[
 p(1)\in\{1,3\},\quad p(2)\in\{2,4\},\quad
 p(3)\in\{2,3,4\},\quad p(4)\in\{1,4\}.
\]
If $p(2)=2$, column 4 must be bare. Otherwise, deleting a new good
from column 4 would leave a package worth at least $2024$ to agent 2.
Her utility on column 2 is at most $1600+4+392+4=2000$.

Suppose $p(4)=1$. Agent 4 needs $z$ because $701+2+83<800$.
Then $p(1)=3$, leaving columns 2 and 4 for agents 2 and 3.
Without $z$, agent 3 can get at most $748+34+2=784<800$ on column 2.
Taking column 4 would force $p(2)=2$, leaving column 4 bare and
worth just $784$ to agent 3. Both possibilities fail. Thus $p(4)=4$,
which forces $p(2)=2$, $p(3)=3$ and $p(1)=1$ in turn.

\paragraph{Why the middle row is optimal.}
Deleting $x$ or $y$ leaves a bare column, and
$\max\{w_{i1},w_{i2}\}\le d_i$ for all $i$. Thus the middle row is
valid. Its gain is $83+392=475$. To exceed it, agent 2 must receive
$y$, since otherwise the two largest contributions sum to
at most $164+115=279$. Since column 4 must be bare, agent 4 cannot
receive $z$. With $y$ assigned to agent 2, the only remaining gain
above $83$ is $164$ from giving $z$ to agent 3. This violates~\eqref{eq:valid}
for agent 1, since deleting $z$ leaves $w_{13}=899>800$.

\paragraph{Why those utilities cannot all be preserved.}
To reach $1992$, agent 2 needs $y$. With $y$ assigned to agent 2,
agent 1 needs $x$ to reach $883$. Each possible placement of $z$ now
violates one of the inequalities in~\eqref{eq:valid}.
\begin{center}
\small
\begin{tabular}{@{}cccl@{}}
\toprule
Recipient of $z$ & Good removed & Comparing agent & Value after removal $>$ own utility\\
\midrule
1 & $x$ & 4 & $701+115=816>800$\\
2 & $y$ & 3 & $748+164=912>800$\\
3 & $z$ & 1 & $899>883$\\
4 & $z$ & 2 & $2024>1992$\\
\bottomrule
\end{tabular}
\end{center}

For comparison, give $x,y$ to agent 1 and $z$ to agent 2, as in the
last row of the first table. The original bounds and the three possible
deletions give the required utilities
\[
 {\left(\max\{d_i,w_{i1}+b_{ix},w_{i1}+b_{iy},w_{i2}\}\right)}_{i=1}^4
          =(915,1600,800,800).
\]
The utilities $(998,1604,800,800)$ meet these bounds. In
Section~\ref{sec:worked} we construct another completion in which
agent 2 receives $1996>1992$ and agent 1 gives up part of her gain.

\Needspace{14\baselineskip}
\section{Matching agents to packages}\label{sec:three}

For a fixed placement of the new goods, the value of every bundle after
a deletion is independent of its owner. This lets us separate two tasks.
First find a suitable placement. Then match each agent to a package
that meets all of that agent's inequalities in~\eqref{eq:valid}.

We prove the three-good case first. The matching criterion and path
exchanges used in its proof will also apply to four goods in
Sections~\ref{sec:split} and~\ref{sec:four}.

\begin{theorem}[Three new goods]\label{thm:three}
If $k=3$, a complete valid assignment exists.
\end{theorem}

\subsection{A matching criterion}\label{sec:matching}

Place the set $T_c$ of new goods on column $c$, with
$G=\bigsqcup_{c\in N} T_c$. Here $T_c$ is indexed by column, whereas
$S_i=T_{p(i)}$ in Section~\ref{sec:model} is indexed by recipient.
Call what remains after removing one new good a \emph{remainder}.
For this placement, the utility required of agent $i$ is
\begin{equation}\label{eq:threshold}
 t_i=\max\Bigl(\{d_i\}\cup
  \{W_i(c,T_c\setminus\{g\}):c\in N,\ g\in T_c\}\Bigr).
\end{equation}
Join agent $i$ to column $c$ in a bipartite graph if
$W_i(c,T_c)\ge t_i$. We say that $i$ \emph{accepts} $c$.
A permutation $p$ gives a valid assignment precisely when
\[
 W_i(p(i),T_{p(i)})\ge t_i\qquad(i\in N),
\]
that is, when the edges $(i,p(i))$ form a perfect matching.

Write $\Gamma(I)$ for the set of columns accepted by at least one
agent in $I$. By Hall's theorem, a perfect matching exists if and only if
\[
                      |\Gamma(I)|\ge |I|\qquad(I\subseteq N).
\]
For completeness, necessity follows by counting matched columns.
For sufficiency, suppose a maximum matching leaves an agent unmatched.
Starting there, follow acceptable edges to columns and matched edges
back to agents. A reachable unmatched column would give an augmenting
path. Otherwise, for the set $I$ of reached agents, every column in
$\Gamma(I)$ is matched to a distinct agent of $I$ other than the
starting agent. Then $|\Gamma(I)|\le |I|-1$, a contradiction.

\begin{lemma}[Leaving one column unmatched]\label{lem:floor}
Fix an agent $s$. Suppose that for every column $c$ with $T_c\ne\varnothing$
there is a matching at the thresholds~\eqref{eq:threshold} that covers
all agents except $s$ and leaves $c$ unmatched. The matching may depend
on $c$. Then a perfect matching exists.
\end{lemma}
\begin{proof}
Consider any $I\subseteq N$. If $\Gamma(I)$ contains a column $c$ with
$T_c\ne\varnothing$, the matching that leaves $c$ unmatched gives
\[
          |\Gamma(I)\setminus\{c\}|\ge |I\setminus\{s\}|\ge |I|-1 .
\]
Counting $c$ as well gives Hall's inequality.

Otherwise $t_i=d_i$ for all $i\in I$. Indeed, if $t_i>d_i$, some
$g\in T_c$ attains the maximum in~\eqref{eq:threshold}, and
\[
      W_i(c,T_c)\ge W_i(c,T_c\setminus\{g\})=t_i .
\]
This would give $c\in\Gamma(I)$ with $T_c\ne\varnothing$.
Each $i\in I$ therefore accepts the original column $i$, since
\[
      W_i(i,T_i)\ge W_i(i,\varnothing)\ge d_i=t_i .
\]
These $|I|$ columns are distinct, as required.
\end{proof}

The last inequality explains the role of the original lower bounds.
An intermediate assignment may give agent $i$ more than
$W_i(i,\varnothing)$. Requiring that larger utility could invalidate
this part of the proof.

\subsection{The envy graph and exchanges along paths}\label{sec:paths}

For $k=3$ or $4$, suppose for a contradiction that no complete valid
assignment exists. Among valid partial assignments, choose one that
maximizes total utility. Among ties, choose one that assigns the most
new goods. There are finitely many choices, and giving every agent
her initial column with no new goods is valid.

Let $u_i$ be agent $i$'s utility in this fixed partial assignment.
We compare any proposed change with $u_i$. The lower bound $d_i$
is fixed by the input, while $t_i$ depends on the proposed placement. For a package $P=(c,S)$, write
$W_i(P)=W_i(c,S)$ and define
\[
                \wits(P)=\{i\in N:W_i(P)>u_i\}.
\]
An agent in $\wits(P)$ is a \emph{witness} for $P$. We call $P$
\emph{safe} if $\wits(P)=\varnothing$ and \emph{safe outside $D$} if
$\wits(P)\subseteq D$. In particular, every remainder in the fixed
assignment is safe by~\eqref{eq:valid}.

\paragraph{The envy graph.}
Draw a directed edge $i\to j$ if $i$ strictly prefers $j$'s current
package to her own. A directed cycle would allow each agent on it to
take the next agent's package. All would gain, and the set of packages,
hence also every remainder, would stay the same. This contradicts
maximality. The graph is therefore acyclic. Every agent is reachable
from some \emph{source}, a vertex with no incoming edge. The package
of a source is safe.

\Needspace{12\baselineskip}
\paragraph{Exchanging packages along a path.}
We adapt the envy paths of Ray Chaudhury et al.~\cite{Charity}.
Consider a path $i_0\to i_1\to\cdots\to i_m$ starting at a source.
If $P_j$ is agent $j$'s current package, make the reassignment
\[
       i_a\gets P_{i_{a+1}}\quad(0\le a<m),\qquad i_m\gets P ,
\]
where $P$ uses the column of $i_0$ and only new goods that were
unassigned or belonged to $P_{i_0}$. If $i_m\in\wits(P)$, every agent
on the path strictly gains, even when $m=0$. Let $u'_i$ be agent $i$'s
new utility. If each remainder of $P$ is safe, then for every agent
$i$ and every remainder $Q$, old or new,
\[
                   u'_i\ge u_i\ge\max\{d_i,W_i(Q)\}.
\]
Thus the exchange preserves validity.
The same construction works on two vertex-disjoint paths starting at
different sources. The two terminal agents may take the two source
columns in either order. The new packages must use disjoint sets of
goods drawn from those initially unassigned or released at the sources.
Any unused new goods remain unassigned.

\begin{lemma}[Sources and unassigned goods]\label{lem:partial}
There are at least two sources, each holding at least one new good.
If a source holds $(c,S)$ and $g$ is unassigned, then some proper
subset $T\subsetneq S\cup\{g\}$ satisfies $W_i(c,T)>u_i$ for some agent $i$.
For every inclusion-minimal such $T$, we have $g\in T$, every
remainder of $(c,T)$ is safe, and no witness for $(c,T)$ is reachable
from that source.
\end{lemma}
\begin{proof}
Try adding $g$ to $(c,S)$. If all remainders were safe, no utility
would decrease and the new assignment would be valid. It would either
be complete or improve our choice, at least by assigning one more good.
Thus a deletion leaves an unsafe package $(c,T)$.

Choose an inclusion-minimal unsafe $T\subsetneq S\cup\{g\}$. For any
$T'\subseteq S$ we have $W_i(c,T')\le W_i(c,S)\le u_i$ for all $i$.
Consequently $g\in T$ and $1\le |T|\le |S|$, so $S$ is nonempty.
Minimality makes every remainder of $(c,T)$ safe.

If a path led from the source to a witness, exchange along that path
with final package $(c,T)$. This increases total utility while using
at most as many goods, since $|T|\le |S|$. Thus no source reaches
all agents. A finite acyclic graph with a unique source would have
every vertex reachable from it.
\end{proof}

\subsection{Two sources}\label{sec:sides}

Suppose just two columns carry new goods. By Lemma~\ref{lem:partial}
their holders are precisely the two sources, say $r$ and $s$. Denote
their columns by $R$ and $S$. We write $R_x$ for $(R,\{x\})$,
$R_{xy}$ for $(R,\{x,y\})$, and $R$ alone for the bare column.
We use the same convention for $S$.

Following Markakis and Santorinaios~\cite[Section~4]{MS2023}, group
agents by which sources can reach them. Write $\operatorname{Reach}(r)$
for all agents reachable from $r$, including $r$ itself, and set
\[
 A=\operatorname{Reach}(r)\setminus\operatorname{Reach}(s),\qquad
 B=\operatorname{Reach}(s)\setminus\operatorname{Reach}(r).
\]
Thus $r\in A$, $s\in B$ and $A\cap B=\varnothing$. Agents reachable
from both sources lie in neither set.

Every path from $r$ to a member of $A$ stays in $A$. If $s$ could
reach any vertex on the path, it could reach the endpoint too.
Every agent outside $A$ is reachable from $s$ along a path avoiding
$A$. In particular, a column held by an agent in $A$ is safe outside
$A$, since an envy edge into $A$ would extend a path from $s$ into
$A$. The same statements hold with $A,r$ and $B,s$ interchanged.

\paragraph{Exchange rule.}
Consider proposed packages $P,Q$ on the two source columns, one on
each, with disjoint sets of new goods and safe remainders.
If they use at most $k-1$ new goods altogether, then for $D=A$ or $B$,
\[
      \wits(P)\cap D\ne\varnothing
              \quad\Longrightarrow\quad \wits(Q)\subseteq D .
\]
Indeed, a witness for $P$ in $D$ and a witness for $Q$ outside $D$
give two vertex-disjoint paths, one within $D$ and the other outside it.
The exchange along these paths would yield a valid partial assignment
of greater total utility.

\paragraph{Completion rule.}
Suppose instead that $P,Q$ use all $k$ goods and all their remainders
are safe. It suffices that one source, say $r$, can reach agents $i,j$
such that
\[
                      W_i(P)\ge u_i,\qquad W_j(Q)\ge u_j .
\]
To see this, leave $s$ unmatched. Shift packages along a path from
$r$ to $i$, ending with $P$. Since no edge enters a source, all
columns passed along this path are bare. Everyone else except $s$
keeps her bare column. This matches all agents except $s$ and leaves
the column of $Q$ unmatched. Using the path to $j$ instead leaves the
column of $P$ unmatched. The paths may overlap and $i$ may equal $j$,
since the two matchings are constructed separately.

Each matched agent $i$ receives at least $u_i$, which is at least $t_i$
because $u_i\ge d_i$ and all remainders are safe. Lemma~\ref{lem:floor}
therefore gives a complete valid assignment.

\subsection{Allocating three new goods}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Suppose $k=3$ and no complete valid assignment exists. The optimal
partial assignment of Section~\ref{sec:paths} uses at most two new goods.
By Lemma~\ref{lem:partial} there are at least two sources and each
holds a new good. Thus there are exactly two sources, with packages
$R_x,S_y$, and one unassigned good $z$. The only proper subset of $\{x,z\}$ containing $z$ is
$\{z\}$. Thus $R_z$ has a witness, and every such witness is
unreachable from $r$, hence belongs to $B$. Applying the same
argument at $s$ gives
\[
             \varnothing\ne\wits(R_z)\subseteq B,\qquad
             \varnothing\ne\wits(S_z)\subseteq A .
\]
All packages with one new good on $R$ or $S$ have safe remainders.
Apply the exchange rule first to $S_z,R_y$ and then to $R_z,S_x$.
Each pair uses two distinct new goods, so
\[
 \begin{aligned}
  \wits(S_z)\cap A\ne\varnothing
      &\quad\Longrightarrow\quad\wits(R_y)\subseteq A,\\
  \wits(R_z)\cap B\ne\varnothing
      &\quad\Longrightarrow\quad\wits(S_x)\subseteq B .
 \end{aligned}
\]
If $\wits(R_y)\ne\varnothing$, applying the rule to $R_y,S_x$ gives
$\wits(S_x)\subseteq A\cap B=\varnothing$. Hence at least one of
$R_y,S_x$ is safe. After interchanging the names of the two sources
and of $x,y$ if needed, assume $R_y$ is safe.

Place $x,y$ on $R$ and $z$ on $S$. The only remainders are
$R_x,R_y,S$. The source packages $R_x,S_y$ are safe, so
$W_i(S)\le W_i(S_y)\le u_i$ by monotonicity. We have already shown
that $R_y$ is safe. Hence for every agent $i$,
\[
 t_i=\max\{d_i,W_i(R_x),W_i(R_y),W_i(S)\}\le u_i .
\]
The source $r$ accepts $R_{xy}$ because $W_r(R_{xy})\ge W_r(R_x)=u_r$.
Also, $r$ reaches some $j\in A$ with $W_j(S_z)>u_j$.
The two paths in the completion rule are the length-zero path at $r$
and a path from $r$ to $j$. They give matchings leaving $S$ and $R$
unmatched, respectively. Lemma~\ref{lem:floor} now gives a perfect
matching, hence a complete valid assignment, a contradiction.
\end{proof}

\Needspace{24\baselineskip}
\subsection{The two matchings in the example}\label{sec:worked}

Return to the middle row of the table in Section~\ref{sec:example}.
The utilities are $u=(883,1992,800,800)$ and the only envy edges
are $1\to3$ and $2\to4$. We can check the proposed placement directly.
Putting $y$ alone on column 1 gives $800+115=915>883$ to agent 1,
whereas putting $x$ alone on column 2 is safe, since
\[
       {(w_{i2}+b_{ix})}_{i=1}^4=(669,1604,782,572)\le u
\]
coordinatewise. We therefore put $x,y$ together on column 2 and
$z$ on column 1. The required utilities are now
\[
 t_i=\max\{d_i,w_{i1},w_{i2}+b_{ix},w_{i2}+b_{iy}\},\qquad
 t=(800,1992,800,800).
\]
Agent 2 values column 2 with $x,y$ at $1996\ge1992$.
She also reaches agent 4, who values column 1 with $z$ at
$701+115=816>800$. The two paths, one of length zero and the other
$2\to4$, give the following matchings. Both leave agent 1 unmatched.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Unmatched column & Agent 2 receives & Agent 3 receives & Agent 4 receives\\
\midrule
1 & $(2,\{x,y\})$ & bare column 3 & bare column 4\\
2 & bare column 4 & bare column 3 & $(1,\{z\})$\\
\bottomrule
\end{tabular}
\end{center}
Here we can complete the first matching simply by giving $(1,\{z\})$
to agent 1. The final utilities are $(802,1996,800,800)$.
Agent 1 gives up part of her earlier gain, but her original guarantee
is met since $d_1=800\le802<883=u_1$.

\Needspace{16\baselineskip}
\section{Four new goods and the seven-good lemma}\label{sec:split}

We now prove Theorem~\ref{thm:four}. It suffices to consider $k=4$.
If $k<4$, add $4-k$ dummy goods and give each package $(c,S)$ the
value $W_i(c,S\cap G)$. Removing the dummy goods at the end leaves
all utilities and all comparisons for the original goods unchanged.

Suppose no complete valid assignment exists and choose an optimal
partial assignment as in Section~\ref{sec:paths}.
Lemma~\ref{lem:partial} implies that at least two new goods are
assigned. Suppose exactly two are assigned. Then each of two sources
holds one of them. Denote the unassigned goods by $g,h$. Apply
Lemma~\ref{lem:partial} at $r$ with $g$ and at $s$ with $h$. As in
the three-good proof,
\[
         \varnothing\ne\wits(R_g)\subseteq B,\qquad
         \varnothing\ne\wits(S_h)\subseteq A .
\]
Both bare remainders are safe. The exchange rule would give
$\wits(S_h)\subseteq B$, contradicting $A\cap B=\varnothing$.

Thus exactly three new goods are assigned, and at least two columns
carry them. There are only two possible distributions.
\begin{itemize}[itemsep=1pt]
\item \emph{One good on each of three columns.} We treat the three
columns and the four new goods as seven indivisible goods. The
lemma below will give a completion.
\item \emph{Two goods on one column and one on another.} Both holders
are sources. Section~\ref{sec:four} uses the exchange rule and local
matchings to complete the assignment.
\end{itemize}

\subsection{Why two matchings are needed}\label{sec:two-matchings}

Treat each original bundle as one indivisible good. Three original
bundles have each received one new good. These three pairs and the
unassigned new good account for seven goods. The remaining $n-3$
original bundles are singletons in this representation.

Can we allocate the seventh good, rearranging the bundles if necessary,
while preserving EFX and meeting a prescribed utility bound for each
agent? Adding the good to a pair creates a triple. Removing one good
from that triple can still leave a pair that another agent envies.

\begin{lemma}[Seven goods with utility thresholds]\label{lem:seven}
Let $n\ge3$. Let $O$ and $H$ be disjoint sets of goods with
$|O|=7$ and $|H|=n-3$. We call the goods in $H$ \emph{outside goods}.
Each agent $i$ has a monotone valuation $v_i:2^{O\cup H}\to\mathbb R$.
Let $q_i$ be the value of her favorite single good in $O$ and let
$\tau_i$ be her required minimum utility. Assume
\[
       \tau_i\ge q_i=\max_{h\in O}v_i(\{h\}) .
\]
A matching is \emph{feasible} if it assigns each listed bundle $Z$ to
a distinct agent $i$ with $v_i(Z)\ge\tau_i$. Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item three disjoint pairs from $O$ and all singletons from $H$ have
a feasible matching, and
\item all singletons from $H$ have a feasible matching leaving three
agents unmatched, each with $\tau_i=q_i$.
\end{enumerate}
The two matchings may give an outside good to different agents.

Then there is a possibly partial EFX allocation $X$ with
$v_i(X_i)\ge\tau_i$ for every $i$, in which each outside good forms
a singleton and one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The goods in $O$ form three bundles of sizes $3,2,2$.
\item Six goods in $O$ form three pairs, and some outside singleton
$\{h\}$ is unenvied, meaning $v_i(X_i)\ge v_i(h)$ for all $i$.
Adding the seventh good to $\{h\}$ gives a complete EFX allocation
meeting every threshold.
\end{enumerate}
\end{lemma}

Appendix~\ref{app:seven} gives a self-contained proof of
Lemma~\ref{lem:seven}. Condition (i) provides a starting allocation.
By (ii), each of the three unmatched agents can accept any pair
containing her favorite good in $O$, since its value is at least
$q_i=\tau_i$.

\paragraph{Why removing the pairs may fail.}
In the setting of Cui, Wang, and Wei~\cite[Lemma~2.1]{CWW}, take
$\tau_i=q_i$ for each pair holder and $\tau_i=v_i(h)$ for each agent
initially holding an outside singleton $\{h\}$. Removing the three
pairs from the matching in (i) then gives (ii). In our application
a pair holder may have $\tau_i>q_i$. This agent must receive an
outside good in (ii), so the two matchings may have to assign that
good to different agents. Section~\ref{sec:separation} gives an example.

\paragraph{How to check (ii).}
Given (i), it suffices to reserve distinct outside goods for the
agents with $\tau_i>q_i$. More precisely, (ii) holds if and only if
there is an injection
\[
 f:\{i:\tau_i>q_i\}\longrightarrow H
          \qquad\text{with}\qquad v_i(f(i))\ge\tau_i .
\]
Necessity follows by restricting the matching in (ii). For sufficiency,
remove the pairs from a copy of (i). Whenever an unmatched agent $i$
has $\tau_i>q_i$, give her $f(i)$, leaving its previous holder unmatched.
No later step can take $f(i)$ away, because $f$ is injective.
Thus the process terminates with all $n-3$ outside goods assigned
and exactly three unmatched agents, each with $\tau_i=q_i$.

\Needspace{13\baselineskip}
\subsection{One new good on each of three columns}

\begin{lemma}\label{lem:embedding}
Suppose a valid partial assignment places three of the four new goods
on distinct columns and leaves one unassigned. Then a complete valid
assignment exists in which each of those three columns still carries
at least one new good.
\end{lemma}
\begin{proof}
Treat each column as a separate indivisible good. Put the three columns
carrying new goods and all four new goods in $O$. Put the remaining
$n-3$ columns in $H$. We will apply Lemma~\ref{lem:seven} in such a way
that each agent receives exactly one column.

\emph{Valuations.}
Choose $K>\max_{i,c,T}\{|W_i(c,T)|,|d_i|\}$, where $T\subseteq G$.
For each bundle $Z$ of goods define
\[
 v_i(Z)=
 \begin{cases}
 0 & \text{if $Z$ contains no column},\\
 K+W_i(c,Z\cap G)&\text{if $c$ is its only column},\\
 2K&\text{if $Z$ contains at least two columns}.
 \end{cases}
\]
Since $0<K+W_i(c,T)<2K$ and $W_i(c,T)$ is nondecreasing in $T$,
these valuations are monotone. Set
\[
 q_i=K+\max_{c\in O\setminus G}W_i(c,\varnothing),\qquad
 \tau_i=\max\{K+d_i,q_i\}.
\]
Here $q_i$ is the largest singleton value in $O$ because a new good
alone is worth zero.

\emph{Verifying (i).}
Let $u_i=W_i(p(i),S_i)$ in the given partial assignment. It gives
three disjoint pairs, each consisting of one column and one new good.
The other columns are singletons. Applying~\eqref{eq:valid} to the
deletion of the new good from each pair gives
\[
 u_i\ge\max\bigl\{d_i,\ \max_{c\in O\setminus G}W_i(c,\varnothing)\bigr\},
 \qquad\text{so}\qquad K+u_i\ge\tau_i .
\]

\emph{Verifying (ii).}
Each agent $i$ with $\tau_i>q_i$ can reserve her original column $i$.
Indeed, its singleton value is
\[
                  K+W_i(i,\varnothing)\ge K+d_i=\tau_i>q_i .
\]
By definition of $q_i$, this column must lie in $H$. The reserved
columns are distinct, so the preceding test applies.

\emph{Returning to the assignment problem.}
Every threshold is positive, so every agent receives a column in
either outcome of Lemma~\ref{lem:seven}. There are $n$ columns for
$n$ agents. Thus each agent receives exactly one, and any unassigned
good must be a new good. In outcome (b) add it to the unenvied
singleton. The three columns in $O$ belong to bundles of size at
least two, so each still carries a new good.

Write the resulting bundles as $\{p(i)\}\cup S_i$. The threshold and
EFX inequalities for a new good $g\in S_j$ are
\[
\begin{aligned}
 K+W_i(p(i),S_i)&\ge \tau_i\ge K+d_i,\\
 K+W_i(p(i),S_i)&\ge K+W_i(p(j),S_j\setminus\{g\}).
\end{aligned}
\]
Canceling $K$ gives precisely~\eqref{eq:valid}.
\end{proof}

\paragraph{What ordinary EFX guarantees.}
For the valuations in Lemma~\ref{lem:embedding}, even a complete EFX allocation without thresholds
gives each agent exactly one column. If one agent has none, her utility
is zero. Another agent must have at least two, so deleting one of them
leaves a bundle the first agent values strictly above zero. Thus the
ordinary $n+4$ existence result~\cite{CWW} would give the right number
of columns per agent. The thresholds also protect the original utilities.

\paragraph{Why (i) alone is insufficient.}
Take three agents and no outside goods. The seven goods are
$O=\{a_1,b_1,a_2,b_2,a_3,b_3,g\}$. Interpret agent indices modulo
three. Set $\tau_i=1$ and
\[
 v_i(Z)=\max\bigl\{\mathbf 1_{\{a_i,b_i\}\subseteq Z},
                 \ 2\mathbf 1_{\{g,a_{i+1}\}\subseteq Z}\bigr\}.
\]
The three private pairs certify (i). Every singleton is worth zero,
so (ii) fails. In a complete allocation meeting the thresholds,
suppose agent $i$ receives $g$. The other two agents need their private
pairs, so $i$ cannot receive $a_{i+1}$ and must also keep her own pair.
Agent $i-1$ then has utility one, yet
\[
      v_{i-1}(\{a_i,b_i,g\}\setminus\{b_i\})
          =v_{i-1}(\{a_i,g\})=2>1 .
\]
Thus EFX fails. For a related obstruction to preserving a pair holder's
utility, see Mahara~\cite[Theorem~17]{Mahara}.

\subsection{When the two matchings must differ}\label{sec:separation}

Even with strictly positive additive values, the two matchings in
Lemma~\ref{lem:seven} can force different owners for the same outside
good. Let the four old bundles be the singletons $h,b,c,d$ in that order.
The four new goods $x,y,z,t$ are strictly smaller than every old good
for every agent.
\begin{center}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
 & \multicolumn{4}{c}{Old goods} & \multicolumn{4}{c}{New goods}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
Agent & $h$ & $b$ & $c$ & $d$ & $x$ & $y$ & $z$ & $t$\\
\midrule
1 &  8 & 6 & 4 & 4 & 2 & 1 & 1 & 1\\
2 & 10 & 4 & 7 & 4 & 1 & 1 & 1 & 1\\
3 & 10 & 4 & 8 & 4 & 1 & 1 & 1 & 1\\
4 &  4 & 4 & 4 & 8 & 1 & 1 & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}
Use these values directly, with $H=\{h\}$ and $O=\{b,c,d,x,y,z,t\}$.
The original utilities, favorite singleton values in $O$, and thresholds are
\[
 {(d_i)}_{i=1}^4=(8,4,8,8),\qquad q=(6,7,8,8),\qquad
 \tau={(\max\{d_i,q_i\})}_{i=1}^4=(8,7,8,8).
\]
Write $bx$ for $\{b,x\}$ and similarly for other bundles.
Leaving $t$ aside, we obtain
\[
                 (bx,h,cy,dz)\qquad\text{with utilities}\qquad (8,10,9,9).
\]
This certifies (i) and is EFX, since deleting a good leaves at most
$q_i$ to each observer $i$. Appending $t$ to $h$ would violate EFX, since
$v_3(\{h,t\}\setminus\{t\})=10>9=v_3(cy)$.

\paragraph{Optimality.}
The total utility $8+10+9+9=36$ is maximal among all assignments with
at most three new goods. If agent 1 holds $h$, the old goods contribute at most
$8+7+8+8=31$. Otherwise agent 1 gets at most $6$ from the old goods,
agents 2 and 3 together get at most $18$, and agent 4 gets at most $8$.
The new goods contribute at most $2+1+1=4$, so the total is at most
$\max\{31,6+18+8\}+4=36$.

\paragraph{Who can receive the outside good?}
Only agent 1 has $\tau_i>q_i$, so (ii) must assign $h$ to her.
In (i), two new goods alone cannot meet any threshold. Thus each of
the three disjoint pairs must contain exactly one of $b,c,d$. If
agent 1 held $h$, agents 2 and 3 would both need $c$ in their pairs.
Agent 4 cannot hold $h$ either, since $v_4(h)=4<8=\tau_4$.
Both remaining choices work, as $(bx,h,cy,dz)$ and $(bx,cy,h,dz)$
show. Thus the possible recipients of $h$ are $\{2,3\}$ in (i)
and $\{1\}$ in (ii).

\paragraph{Which utilities are protected?}
Consider two complete allocations, obtained from one another by
exchanging $x$ and $y$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Allocation & Utilities & Largest values after a deletion\\
\midrule
$(by,h,cxz,dt)$ & $(7,10,10,9)$ & $(6,8,9,8)$\\
$(bx,h,cyz,dt)$ & $(8,10,10,9)$ & $(6,8,9,8)$\\
\bottomrule
\end{tabular}
\end{center}
For both allocations the last column gives each observer's maximum
over all bundles and all single-good deletions. Both are EFX and
let agent 2 retain the $10$ she receives as the outside holder in the
partial allocation.
Agent 1 holds a pair in that partial allocation. The first completion
gives her $6+1=7$, above $q_1=6$ but below the required $\tau_1=8$.
The second gives her $6+2=8$ and meets all four thresholds. Thus
preserving the outside holder's utility alone does not guarantee
agent 1 her original utility.

\Needspace{14\baselineskip}
\section{Four new goods and two source columns}\label{sec:four}

It remains to consider an optimal partial assignment in which the
sources $r,s$ hold $R_{ab},S_c$, respectively, and $g$ is unassigned.
As in Section~\ref{sec:sides}, $A$ consists of the agents reachable
only from $r$, and $B$ of those reachable only from $s$. Write
$R_T=(R,T)$ for $T\subseteq G$, with $R_{\varnothing}=R$, and use
the same convention for $S$. Since no agent envies a source,
monotonicity gives
\begin{equation}\label{eq:safe}
 W_i(R_T)\le W_i(R_{ab})\le u_i\quad(T\subseteq\{a,b\}),\qquad
 W_i(S)\le W_i(S_c)\le u_i
\end{equation}
for every agent $i$.

Placing the last good may raise the deletion threshold $t_i$ above
$u_i$. We will choose the placement so that all agents with $t_i>u_i$
lie in a single set, either $A$ or $B$. To apply Lemma~\ref{lem:floor}, we will then show
how to leave each column carrying new goods unmatched in turn.

\subsection{Raising the utility bounds}

\begin{lemma}\label{lem:raise}
Consider $m$ agents and $m+1$ columns. Increase the lower bounds from
$b_i$ to $b'_i\ge b_i$ and allow the value of each column to each
agent to increase or stay the same. Suppose a matching at the new
bounds covers all agents and leaves column $F$ unmatched. Suppose also
that each agent $i$ with $b'_i>b_i$ accepts $F$ at the new bound.
Then any column that could be left unmatched at the old bounds can
still be left unmatched at the new bounds.
\end{lemma}
\begin{proof}
Let $K$ be such a column. For a set $I$ of agents, let $\Gamma'(I)$ be the
columns acceptable to at least one member of $I$ at the new bounds.
By Hall's theorem it suffices to prove
\[
                  |\Gamma'(I)\setminus\{K\}|\ge |I|.
\]
If no bound increased in $I$, the old matching avoiding $K$ still gives
$|I|$ acceptable columns for $I$. Otherwise the new matching gives
$|I|$ columns distinct from $F$, and an agent in $I$ whose bound
increased also accepts $F$. Thus $|\Gamma'(I)|\ge |I|+1$, which suffices
even after deleting $K$.
\end{proof}

\Needspace{11\baselineskip}
\paragraph{Matching the agents in one set.}
Fix $D=A$ or $D=B$ and let $o$ be its source. For each
$j\in D\setminus\{o\}$, let $H_j$ be the bare column currently held by
$j$. We match the $|D|$ agents in $D$ to the $|D|+1$ columns
\[
                  \{R,S\}\cup\{H_j:j\in D\setminus\{o\}\}.
\]
Call this a \emph{local matching}. At bounds $u_i$, we can leave $R$
unmatched if the proposed package on $S$ is worth at least $u_i$ to
some $i\in D$. Indeed, follow a path from $o$ to $i$ within $D$.
Give each agent before $i$ the next agent's column, give $i$ the package
on $S$, and let all others in $D$ keep their columns. Likewise, we can
leave $S$ unmatched if some $i\in D$ values the package on $R$ at least
$u_i$. These reassignments still work if we add goods to any $H_j$,
since its value can only increase.

\paragraph{What suffices for a completion.}
Place all four new goods on the local columns and compute the thresholds
$t_i$ in~\eqref{eq:threshold}. We need two facts.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Outside $D$.} Each agent $i\notin D$ satisfies $t_i\le u_i$.
\item \emph{Inside $D$.} For each column carrying new goods, some local
matching leaves it unmatched and gives each $i\in D$ at least $\max\{u_i,t_i\}$.
\end{enumerate}
Extend each such matching by letting every agent outside $D$ except
the other source keep her bare column. By (i) these agents meet their
thresholds. Only the other source is unmatched in all these matchings,
so Lemma~\ref{lem:floor} gives a complete valid assignment.

\Needspace{17\baselineskip}
\subsection{Assigning the last good}\label{sec:one}

Put $y$ on $S$ and let $L=G\setminus\{y\}$. We choose a pair of goods
from $L$ for $R$, leaving one good to add to the unmatched column.
We choose the pair and the local matching together, so the pair may
depend on who receives $R$.

\begin{lemma}[One unassigned good]\label{lem:one}
Suppose $\varnothing\ne\wits(S_y)\subseteq D$.
Let $\mathcal P$ be a family of two-element subsets of $L$ satisfying
the following conditions.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For every $P\in\mathcal P$, $R_P$ is safe outside $D$.
For some $P\in\mathcal P$ and $i\in D$, $W_i(R_P)\ge u_i$.
\item Each $R_j$ with $j\in L$ is safe, and $R_Q$ is safe for every
two-element subset $Q$ of $L$ outside $\mathcal P$.
\item If $P\in\mathcal P$ and $L\setminus P=\{\ell\}$, then $S_\ell$ is safe.
\end{enumerate}
Then a complete valid assignment exists.
\end{lemma}
\begin{proof}
Use the packages $R_P,S_y$ and the bare columns $H_j$. Among all
choices of $P\in\mathcal P$ and local matchings giving each $i\in D$
utility $w_i\ge u_i$, maximize $\sum_{i\in D}w_i$. A matching exists
for every $P$ because a witness for $S_y$ in $D$ lets us leave $R$
unmatched.

Write $F$ for the unmatched column and $\ell$ for the remaining good.
Add $\ell$ to $F$. The table lists every possible result on that column.
\[
\begin{array}{@{}lll@{}}
\toprule
 F & \text{Final package} & \text{Possible remainders}\\
\midrule
 H_j & (H_j,\{\ell\}) & H_j\\
 S   & S_{y\ell} & S_y,\ S_\ell\\
 R   & R_L & R_Q\quad(Q\subseteq L,\ |Q|=2)\\
\bottomrule
\end{array}
\]
Every remainder on a matched column is safe by (b) and~\eqref{eq:safe}.
Every remainder in the table is safe outside $D$. This follows for
$H_j$ from Section~\ref{sec:sides}, for $S_y,S_\ell$ from the hypothesis
and (c), and for $R_Q$ from (a) and (b). Since $d_i\le u_i$, this
proves (i).

\Needspace{10\baselineskip}
\emph{The bounds inside $D$.}
No agent in $D$ can gain by moving to the unmatched column before
we add $\ell$. Such a move would preserve the lower bounds and
increase the sum. If $F=R$, the matching uses no package on $R$, so we can also
change the chosen pair to any $Q\in\mathcal P$ before making the move.
Consequently, for every $i\in D$,
\[
 w_i\ge
 \begin{cases}
 W_i(H_j) & \text{if } F=H_j,\\
 W_i(S_y) & \text{if } F=S,\\
 \displaystyle\max_{Q\in\mathcal P} W_i(R_Q) & \text{if } F=R .
 \end{cases}
\]
All other remainders in the table are safe by (b) or (c), so
$w_i\ge\max\{u_i,t_i\}$.

\emph{Leaving each column unmatched.}
Fix the final packages. Each source column is worth at least $u_i$ to
some $i\in D$. For a matched column take its holder. For an unmatched
$S$ use a witness for $S_y$, and for an unmatched $R$ use (a) and
$W_i(R_L)\ge W_i(R_Q)$ for every $Q\in\mathcal P$. The local paths
therefore let us leave either $R$ or $S$ unmatched at bounds $u_i$.

Raise those bounds to $\max\{u_i,t_i\}$. The maximizing matching meets
them and still leaves $F$ unmatched. If $t_i>u_i$, a remainder on $F$
must attain $t_i$, so by monotonicity agent $i$ accepts the final
package on $F$ at the raised bound. Lemma~\ref{lem:raise} preserves
both choices $R,S$. The only other column that could carry a new good
is $F$ itself. This gives the required local matchings.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Assigning the last two goods}

\begin{lemma}[Two unassigned goods]\label{lem:two}
Let $G=\{x,y,h,\ell\}$. Suppose
\[
 \varnothing\ne\wits(R_x)\subseteq D,\qquad
 \varnothing\ne\wits(S_y)\subseteq D .
\]
If $J_h,J_\ell,J_{h\ell}$ are safe for each $J\in\{R,S\}$,
then a complete valid assignment exists.
\end{lemma}
\begin{proof}
Start with $R_x,S_y$ and the bare columns $H_j$. The local paths let
us leave either $R$ or $S$ unmatched at bounds $u_i$. Among local
matchings at these bounds, maximize the sum of utilities. Write $w_i$
for the resulting utilities and $F$ for the unmatched package.
Write $F+z$ for $F$ with good $z$ added. As in the preceding proof,
no agent in $D$ gains by switching to $F$, so
\[
            w_i\ge b_i:=\max\{u_i,W_i(F)\}\qquad(i\in D).
\]
The package $F$ is safe outside $D$, whether it is $R_x$, $S_y$ or $H_j$.

\emph{Agents outside $D$.}
We claim that
\[
             W_i(F+z)\le u_i\qquad (i\notin D,\ z\in\{h,\ell\}).
\]
Otherwise, take a path in the original envy graph from the other
source to an agent outside $D$ who strictly prefers $F+z$. By
Section~\ref{sec:sides}, the path stays outside $D$ and
may have length zero. Keep the local matching, shift the columns
along this path and give its last agent $F+z$. All agents off the path
outside $D$ keep their bare columns. The path uses only bare columns
after its start, and the local matching together with $F$ accounts for
both source columns. Thus we have assigned exactly $x,y,z$.

Deleting $z$ leaves $F$, worth at most $w_i$ inside $D$ and at most
$u_i$ outside. If $F$ already contained a new good on a source column
$J$, deleting that good leaves the safe package $J_z$. Every other
deletion leaves a bare source column. This assignment is valid and
strictly improves total utility, since every agent on the path gains
and no one loses. This contradicts the optimality of the partial
assignment chosen in Section~\ref{sec:paths} and proves the claim.

\Needspace{10\baselineskip}
\emph{Putting both goods on the same column.}
First suppose
\[
            w_i\ge\max\{W_i(F+h),W_i(F+\ell)\}\qquad(i\in D).
\]
Add both goods to $F$. Deleting one of them leaves $F+\ell$ or $F+h$.
If $F$ already contained a new good, deleting it leaves $J_{h\ell}$,
which is safe. Thus (i) follows from the claim, and $w_i\ge\max\{u_i,t_i\}$
in $D$. Whenever $t_i>u_i$, the final package on the unmatched column
is worth at least $t_i$ by monotonicity. Lemma~\ref{lem:raise} now
preserves the option to leave either source column unmatched as we
raise $u_i$ to $\max\{u_i,t_i\}$. The maximizing matching already leaves
the column of $F$ unmatched, as required in (ii).

\emph{Putting the goods on different columns.}
Otherwise, rename $h,\ell$ so that $W_i(F+h)>w_i$ for some $i\in D$.
Before adding either good, raise the bounds from $u_i$ to $b_i$.
The maximizing matching leaves $F$ unmatched and meets these bounds.
If $b_i>u_i$, then $b_i=W_i(F)$. By Lemma~\ref{lem:raise} we can still
leave either source column unmatched, as well as the column of $F$.

Now add $h$ to $F$ and maximize the sum again subject to $b_i$.
Write $w'_j$ for the new utilities. Switching agent $i$ to $F+h$ in
the first matching gives
\[
          \sum_{j\in D}w'_j
          \ \ge\ \sum_{j\in D}w_j+W_i(F+h)-w_i
          \ >\ \sum_{j\in D}w_j .
\]
Hence the new matching uses $F+h$. Otherwise it would have been
feasible in the first maximization, contradicting this strict
inequality. Let $F'$ be the newly unmatched package. It was matched
before, so it is on a different column from $F$. The same switching
argument gives
\[
       w'_i\ge\max\{b_i,W_i(F')\}
              =\max\{u_i,W_i(F),W_i(F')\}\qquad(i\in D).
\]

Add $\ell$ to $F'$. Deleting $h$ or $\ell$ leaves $F$ or $F'$,
respectively. Both were among the initial local packages, so both
are safe outside $D$. All other remainders are bare source columns,
$J_h$ or $J_\ell$, each safe. This proves (i) and gives
\[
           \max\{u_i,t_i\}=\max\{b_i,W_i(F')\}\le w'_i
           \qquad(i\in D).
\]
Apply Lemma~\ref{lem:raise} once more, comparing the packages
\emph{before either addition} at bounds $b_i$ with the final packages
at bounds $\max\{u_i,t_i\}$. No value has decreased. Every bound that
increased is now $W_i(F')\le W_i(F'+\ell)$, and the new matching leaves
$F'+\ell$ unmatched. We retain the options to leave $R$, $S$ or the
column of $F$ unmatched. Together with the column of $F'$ these include
every column carrying new goods, as required in (ii).
\end{proof}

\Needspace{22\baselineskip}
\subsection{Completing the proof by cases}\label{sec:cases}

Return to $R_{ab},S_c$ and the unassigned good $g$.
Lemma~\ref{lem:partial} applied at $s$ gives
$\varnothing\ne\wits(S_g)\subseteq A$, since $\{g\}$ is the only
possible minimal unsafe subset of $\{c,g\}$. Applying the exchange
rule with $S_g$ gives
\[
 \wits(R_c)\subseteq A,\qquad
 \wits(R_c)=\varnothing
 \ \Longrightarrow\
 \wits(R_{ac})\cup\wits(R_{bc})\subseteq A .
\]
Indeed, $R_c$ has the safe remainder $R$, and when $R_c$ is safe,
all remainders of $R_{ac},R_{bc}$ are safe by~\eqref{eq:safe}.

The table gives the initial choices for the two lemmas. In the last
case we will rename $a,b$ if necessary.
\begin{center}
\small
\begin{tabular}{@{}clcllc@{}}
\toprule
 & Condition & $D$ & Options on $R$ & On $S$ & Lemma\\
\midrule
1 & $R_g,R_c$ unsafe & $A$ & $R_c$ & $S_g$ &\ref{lem:two}\\
2 & $R_g$ unsafe, $R_c$ safe & $A$ & $R_{ab}$ and any unsafe $R_{ac},R_{bc}$ & $S_g$ &\ref{lem:one}\\
3 & $R_g$ safe & $B$ & $R_{ag}$ and, if unsafe, $R_{cg}$ & $S_b$ &\ref{lem:one}\\
\bottomrule
\end{tabular}
\end{center}

In Cases 1 and 2, $R_g$ is unsafe. Since $R$ is safe,
Lemma~\ref{lem:partial} at $r$ and the exchange rule give
\[
       \varnothing\ne\wits(R_g)\subseteq B,\qquad
       \wits(S_a)\cup\wits(S_b)\subseteq B .
\]
We will repeatedly use the fact that if a package is safe outside $A$
and safe outside $B$, it is safe everywhere because $A\cap B=\varnothing$.

\paragraph{Case 1. Both $R_g$ and $R_c$ are unsafe.}
Here $\varnothing\ne\wits(R_c)\subseteq A$. Exchanging $R_c$ with each
of $S_a,S_b$ gives
\[
             \wits(S_a)\cup\wits(S_b)\subseteq A\cap B=\varnothing.
\]
Now $S_{ab}$ has safe remainders. Exchanges with $R_c$ and $R_g$
give $\wits(S_{ab})\subseteq A\cap B=\varnothing$ as well. Together
with~\eqref{eq:safe}, this proves safety of $J_a,J_b,J_{ab}$ for both
$J=R,S$. Lemma~\ref{lem:two} applies to $R_c,S_g$ with $D=A$.

\paragraph{Case 2. $R_g$ is unsafe and $R_c$ is safe.}
Use $S_g$ and $D=A$. Take $L=\{a,b,c\}$ and include $\{a,b\}$ in
$\mathcal P$. Of the two remaining pairs, include precisely those
whose packages on $R$ are unsafe. All these packages are safe outside $A$, and
$W_r(R_{ab})=u_r$ with $r\in A$. All three packages $R_a,R_b,R_c$
and all omitted pairs are safe.

For $\{a,b\}$ the remaining good is $c$, and $S_c$ is safe. For any
other $P\in\mathcal P$, $R_P$ has a witness in $A$ and the remaining
good $\ell$ is $a$ or $b$. The exchange rule with $R_P$ gives
$\wits(S_\ell)\subseteq A$. We already know
$\wits(S_\ell)\subseteq B$, so $S_\ell$ is safe.
This verifies all conditions of Lemma~\ref{lem:one}.

\paragraph{Case 3. $R_g$ is safe.}
If both $R_{ag}$ and $R_{bg}$ were safe, adding $g$ to $R_{ab}$ would
give a completion, since the third remainder $R_{ab}$ is safe too.
Rename $a,b$ so that $R_{ag}$ is unsafe. Both $R_a$ and $R_g$ are
safe, so Lemma~\ref{lem:partial} gives
$\varnothing\ne\wits(R_{ag})\subseteq B$.

If $S_b$ were safe, $S_{bc},R_{ag}$ would have safe remainders and
\[
                  W_s(S_{bc})\ge W_s(S_c)=u_s .
\]
Since $s$ reaches a witness for $R_{ag}$ in $B$, the completion rule
would apply. Thus $S_b$ is unsafe, and exchange with $R_{ag}$ yields
$\varnothing\ne\wits(S_b)\subseteq B$.

Use $S_b$ and $D=B$, so $L=\{a,c,g\}$. Exchange with $S_b$ gives
$\wits(R_c)\subseteq B$. Since $\wits(R_c)\subseteq A$ as well,
$\wits(R_c)=\varnothing$. The packages
$R_a,R_c,R_g$ are therefore all safe. Applying the exchange rule with
$S_b$ to each pair on $R$ now gives
\[
       \wits(R_{ac})\cup\wits(R_{ag})\cup\wits(R_{cg})\subseteq B .
\]
Also $\wits(R_{ac})\subseteq A$ by exchange with $S_g$, so $R_{ac}$
is safe. Take $\mathcal P$ to contain $\{a,g\}$, and include $\{c,g\}$
exactly when $R_{cg}$ is unsafe. Conditions (a) and (b) of
Lemma~\ref{lem:one} hold, and for $\{a,g\}$ condition (c) follows from
safety of $S_c$.

It remains to show that $S_a$ is safe if $\{c,g\}\in\mathcal P$. In that
event $R_{cg}$ has a witness in $B$, so $\wits(S_a)\subseteq B$ by
exchange. To show that $\wits(S_a)\subseteq A$, suppose $R_{bc}$ were safe.
Then $R_{abc}$ would have the three safe remainders $R_{ab},R_{ac},R_{bc}$.
Since $W_r(R_{abc})\ge u_r$ and $r$ reaches a witness for $S_g$ in
$A$, the completion rule would apply to $R_{abc},S_g$. Hence
$\varnothing\ne\wits(R_{bc})\subseteq A$ by exchange with $S_g$.
Exchange with $R_{bc}$ gives
$\wits(S_a)\subseteq A\cap B=\varnothing$. Lemma~\ref{lem:one} now gives a
completion in Case 3 as well.

This exhausts the possibilities and proves Theorem~\ref{thm:four}.
\hfill$\square$

\Needspace{18\baselineskip}
\section{Common tiers and algorithms}\label{sec:efx}

\subsection{Adding one tier at a time}

The proof of Theorem~\ref{thm:physical} uses additivity only to compare
the effects of removing an old good and a new good from the same bundle.
For monotone valuations, it suffices that the order between the two
goods be preserved when other goods are present. More precisely, for
every agent $i$, old good $h\in M$ and new good $g\in G$, assume
\begin{equation}\label{eq:context}
 v_i(T\cup\{h\})\ge v_i(T\cup\{g\})
 \qquad\bigl(T\subseteq (M\cup G)\setminus\{h,g\}\bigr).
\end{equation}
Indeed, take $T=B_j\setminus\{h,g\}$ for a bundle containing both goods.
Then
\[
 v_i(B_j\setminus\{h\})=v_i(T\cup\{g\})
     \le v_i(T\cup\{h\})=v_i(B_j\setminus\{g\}) .
\]
The rest of the proof applies without change.

\paragraph{Why singleton comparisons can fail.}
Give each of two agents two old goods. Let $g$ be the only new good.
Both agents have the same monotone valuation
\[
 v(S)=|S\cap M|+
 \begin{cases}
 3 & \text{if }g\in S\text{ and }S\cap M\ne\varnothing,\\
 0 & \text{otherwise}.
 \end{cases}
\]
The original allocation is EFX and $v(g)=0<1=v(h)$ for every old
good $h$. Yet adding $g$ to either pair violates EFX\@. Removing an old
good from that bundle leaves $\{h,g\}$ for some old $h$, worth
$1+3=4$ to the other agent, whose own bundle is worth only $2$.

\paragraph{Common tiers.}
A common tiered ranking is an ordered partition $G_1,\ldots,G_r$ of
the goods such that, for every agent $i$,
\[
           h\in G_a,\quad g\in G_b,\quad a<b
           \quad\Longrightarrow\quad v_i(h)\ge v_i(g).
\]
Agents may order goods within a tier differently.

\begin{corollary}[Common tiers]\label{cor:blocks}
For nonnegative additive valuations, a common tiered ranking with
$|G_a|\le4$ for all $a$ guarantees a complete EFX allocation. For
monotone valuations the same conclusion holds if every comparison
between tiers satisfies~\eqref{eq:context}.
\end{corollary}
\begin{proof}
Start with $n$ empty bundles as in AFTD's proof for pairs~\cite{AFTD}.
At step $a$ take $M=G_1\cup\cdots\cup G_{a-1}$ and $G=G_a$.
Theorem~\ref{thm:physical} or its monotone version extends the current
EFX allocation of $M$ to one of $M\cup G_a$. By induction all goods
are allocated after $r$ steps.
\end{proof}

A valuation $v$ is \emph{cancelable}~\cite[Section~4]{MS2023} if for
all sets $X,Y$ and every $g\notin X\cup Y$,
\[
 v(X\cup\{g\})>v(Y\cup\{g\})\quad\Longrightarrow\quad v(X)>v(Y).
\]

\begin{corollary}[Cancelable valuations]\label{cor:cancel}
For monotone cancelable valuations, a common tiered ranking with at
most four goods per tier guarantees a complete EFX allocation.
Given value oracles and the promise of cancelability, we can recognize
such a ranking and compute the allocation in polynomial time.
\end{corollary}
\begin{proof}
By contraposition, $v(X)\le v(Y)$ implies
$v(X\cup\{g\})\le v(Y\cup\{g\})$. Adding the goods of any set $T$
disjoint from $X\cup Y$ one by one gives
\[
             v(X)\le v(Y)\quad\Longrightarrow\quad
             v(X\cup T)\le v(Y\cup T).
\]
Taking $X=\{g\}$ from a later tier and $Y=\{h\}$ from an earlier one
gives~\eqref{eq:context}, including ties. Corollary~\ref{cor:blocks}
gives existence. We prove the time bound below.
\end{proof}

This extends the result of Markakis and Santorinaios~\cite{MS2023}
for tiers of size at most three, as proposed
in~\cite[Chapter~7]{Santorineos2022}. For four agents with additive
valuations, the iteration in~\cite{NaraBottom} allows one agent,
possibly different at each step, to disregard the order of the new
tier relative to the old goods.

\subsection{Computing the allocation}

\paragraph{Finding the tiers.}
For $m$ goods, query all $nm$ singleton values. Form a graph on
the goods in which $g,h$ are adjacent if two agents rank them
strictly in opposite orders, that is, if for some $i,j$,
\[
                v_i(g)>v_i(h)\qquad\text{and}\qquad v_j(g)<v_j(h).
\]
A common ranking with at most four goods per tier exists precisely
when every connected component has at most four vertices.

To prove necessity, observe that the endpoints of an edge must lie
in the same tier, hence so must an entire connected component.
Conversely, goods in different components are comparable by unanimous
weak preference. Fix a good $x$ outside a component. If $g,h$ are
adjacent in it, we cannot have
\[
          v_i(g)\ge v_i(x)\ge v_i(h)\qquad\text{for every }i,
\]
since this contradicts adjacency. The reverse chain is impossible too.
Thus $x$ lies on the same side of $g$ and $h$ in the unanimous order.
Following paths in each of two components shows that their relative
order is independent of the goods compared. This order is transitive
by the inequalities on singleton values. Two singleton components
with identical values for all agents may be ordered arbitrarily.
We may therefore take the ordered components as the tiers.

\paragraph{Assigning one tier.}
At the start of each tier $G$ of $k\le4$ goods, let $A$ be the current
allocation and set $d_i=v_i(A_i)$. Compute $W_i(c,T)=v_i(A_c\cup T)$
for every agent $i$, column $c$ and $T\subseteq G$. This takes at most
$2^k n^2$ value queries, including $d_i=W_i(i,\varnothing)$.
For each of the $n^k$ maps $\ell:G\to N$, place $T_c=\ell^{-1}(c)$
on column $c$ and compute $t_i$ from~\eqref{eq:threshold}.
Join $i$ to $c$ if $W_i(c,T_c)\ge t_i$. By Theorem~\ref{thm:four},
some map yields a perfect matching. If $p$ is this matching, the next
allocation gives $A_{p(i)}\cup T_{p(i)}$ to agent $i$.

Finding a maximum matching by augmenting paths takes $O(n^3)$
operations per map. Counting comparisons, arithmetic and table lookups
at unit cost, the time per tier is $O(n^{k+3})$, at most $O(n^7)$.
Finding and ordering the components takes $O(nm^2)$ comparisons.
With at most $m$ tiers the entire algorithm uses
\[
    \text{at most } nm+16mn^2\text{ value queries}
    \qquad\text{and}\qquad O(nm^2+mn^7)\text{ operations}.
\]

\subsection{Beyond four new goods}
With five new goods, an optimal partial assignment could leave one
good unassigned and distribute the other four across columns in the
pattern $(1,1,1,1)$ or $(2,1,1)$. Lemma~\ref{lem:seven} covers neither pattern. Bratby~\cite{BratbyFive} treats the corresponding
four pairs and the triple with two pairs for ordinary additive EFX
with $n+5$ goods. The extension problem also requires preserving the
utility of each agent in the original allocation.

For arbitrary monotone functions $W_i(c,S)$, there is an upper bound.
The counterexample with seven new goods in~\cite[Section~6]{MathProofsThree}
adapts the monotone EFX instance of Akrami et al.~\cite[Section~3.1.1]{Akrami}
by making one good a permanent part of a column, exempt from deletion.
The resulting instance admits no complete valid assignment.
A guarantee for any larger number would imply one for seven by
adding dummy goods. Thus the largest universal bound for the
monotone assignment problem lies between four and six. Our arguments
leave five and six undecided.

The obstruction uses nonadditivity. For additive valuations, a
guarantee for arbitrarily many new goods would imply general EFX
existence. Take $M=\varnothing$ and $G=U$. Every new good is then
universally small relative to $M$ because there is no old good to
compare it with.

\paragraph{Use of AI tools.}
OpenAI Codex assisted with developing and checking the proofs, constructing examples, writing verification scripts, searching
the literature, and drafting and revising the manuscript. The finite
checks concern individual examples and bounded instances. The general
results rest on the proofs given here.

\clearpage
\appendix
\section{Proof of the seven-good lemma}\label{app:seven}

We prove Lemma~\ref{lem:seven} by adapting the matching and coloring
arguments of Cui, Wang, and Wei~\cite[Sections~3--6]{CWW}. Throughout
the proof the thresholds $\tau_i$ are fixed. By (i) we can
assign three disjoint pairs of goods in $O$ and all the singletons in
$H$. By (ii) we can assign the singletons in $H$ so that the three
unmatched agents form a set $C$ with
\[
     \tau_i=q_i=\max_{h\in O}v_i(h) \qquad(i\in C).
\]
Fix this second matching. It lets us change who is unmatched
without changing who holds any pair. The two matchings can assign
the same outside good to different agents.

Suppose neither outcome of the lemma is possible. We first use the
failure of EFX after adding the seventh good to derive a rule for
replacing pairs in a matching. Applying this rule to an optimal choice
of pairs forces the three agents in $C$ to share a favorite good.
On the six remaining goods, the same rule gives incompatible
constraints on the pairs that can be assigned together.

\subsection{Matchings of pairs and singletons}\label{app:matchings}

Regard the seven goods in $O$ as vertices. Write $ab$ for the edge
$\{a,b\}$, a pair of distinct goods. A \emph{list} is a multiset of at
most three edges. For a list of length $k$, we must assign the $k$
entries and the $n-3$ singletons in $H$ to $n-3+k$ distinct agents.
The matching is \emph{feasible} if each matched agent $i$ receives a
bundle of value at least $\tau_i$. A list is feasible if it admits such
a matching. An edge $e$ is feasible if the list $(e)$ is feasible.

Lists allow edges to overlap or repeat. For instance, the three entries
of $(ab,ac,ac)$ go to distinct agents even though two are copies of $ac$.
This lets us replace a single entry without having to move every
occurrence of a good. A list represents an allocation only when its
edges are pairwise disjoint. A feasible triple of disjoint edges gives
a partial EFX allocation $X$ with just one good of $O$ left over.
Indeed, removing a good leaves either the empty set or a singleton in
$O$, so for all $i,j$ and $g\in X_j$,
\[
       v_i(X_j\setminus\{g\})\le q_i\le\tau_i\le v_i(X_i).
\]

\paragraph{Choosing the unmatched agents.}
Whenever an unmatched agent outside $C$ exists, give that agent the
singleton assigned to her by (ii). Its previous holder is now unmatched.
Every such step places one more singleton with its designated holder,
since distinct agents have distinct designated singletons. After at
most $|H|$ steps all $3-k$ unmatched agents belong to $C$, and the
holders of the $k$ edges have stayed the same.

For each $i\in C$, fix a favorite good $h_i$ in $O$. If $i$ is
unmatched, we can add \emph{any} edge $e$ containing $h_i$ to the list
by assigning it to $i$, since
\[
              v_i(e)\ge v_i(h_i)=q_i=\tau_i.
\]
In particular, for any feasible two-entry list we can arrange that
its sole unmatched agent lies in $C$ and then add any edge through
that agent's favorite.

\paragraph{Comparing matchings.}
Rank bundles for each agent by value, then by size (larger first),
then by a fixed strict order. Count an unmatched agent's bundle as
empty. Compare matchings lexicographically in a fixed order of agents.
The first agent to receive different bundles decides the comparison.
Rank a feasible list by its best matching. Different lists have
different ranks because the assigned bundles determine the list,
including multiplicities.

\Needspace{13\baselineskip}
\paragraph{Alternating paths.}
Consider two feasible matchings, called left and right. Draw them on
the same bipartite graph of agents and bundles. Identify the two copies
of each outside singleton. For each edge of $O$, identify as many
copies as possible across the two lists. Any excess copies of this
edge occur on just one side.

Start at an excess copy on the left. Follow its left assignment to an
agent, then the agent's right assignment to a bundle, and continue
alternately. Each vertex has at most one assignment of each kind, so
these paths are disjoint. There are two possible endpoints.
\begin{itemize}
\item \emph{An agent unmatched on the right.} Give every agent on the
path her left bundle in the right matching. This adds the starting
entry to the right list and matches the endpoint. All previously
matched agents on the right remain matched.
\item \emph{An excess copy on the right.} Exchange the left and right
bundles of every agent on the path. The lists trade their endpoint
entries and the matched agents on each side stay the same. The two
endpoint entries differ, so at least one agent changes bundles.
At the first such agent in the fixed order, one matching improves
strictly and the other gets worse.
\end{itemize}
Each reassigned agent receives a bundle she held in the other matching,
so feasibility is preserved. If the list lengths are $k$ on the left
and $\ell<k$ on the right, the number of
excess copies on the left exceeds that on the right by $k-\ell$.
Thus at least $k-\ell$ paths end at unmatched agents. In particular
we can always \emph{augment} a shorter list by some excess entry of a
longer feasible list. Deleting entries also preserves feasibility.

\paragraph{Changing the allowed edges.}
Among feasible lists using edges from a given set, with repetitions
allowed, first maximize length and then rank. Keep or enlarge the set.
We may also require one additional edge outside the resulting set to
appear exactly once. Assume the new problem is feasible. For each
originally allowed edge $e$, the two optimal lists satisfy
\[
 \#\{\text{copies of }e\text{ in the new list}\}
 \ \le\ \#\{\text{copies of }e\text{ in the old list}\}.
\]
Indeed, if the new optimum has an excess copy of $e$, follow its path
to the old optimum. An augmentation increases the old length, since
$e$ was already allowed. An exchange trades two originally allowed
edges and keeps the required edge, if any. It improves one optimum
at the same length. Both possibilities contradict optimality.

\subsection{Replacing a pair when completion fails}\label{app:replacement}

We now show how a failed completion lets us replace a pair while
keeping the same agents matched~\cite[cf.\ Lemma~3.1]{CWW}.
An edge is \emph{extendible} if it belongs to a feasible triple of
disjoint edges. Two edges in such a triple are \emph{partners}.
For partners $x,y$, set $T=O\setminus(x\cup y)$. Consider the lists
\[
        (x,y,p),\qquad (x,p,q),\qquad (y,p,q),
        \qquad p,q\in\binom{T}{2}.
\]
We allow $p=q$. At least one list of the first form is feasible
because $x,y$ are partners. Choose the highest-ranking feasible list
among all three forms.

\Needspace{11\baselineskip}
\paragraph{The optimum contains exactly one of $x,y$.}
Suppose it is $(x,y,p)$, and denote its best matching by $X$. Give
the unique good in $T\setminus p$ to the holder of $p$, obtaining $Y$.
The bundles in $O$ now have sizes $3,2,2$, and $v_i(Y_i)\ge v_i(X_i)
\ge\tau_i$ for every $i$. By assumption $Y$ fails EFX\@. Deletions
from the unchanged bundles still leave values at most $q_i$. Thus
for some agent $i$ and some good $g\in T$ we have
\[
       v_i(T\setminus\{g\})>v_i(Y_i)\ge v_i(X_i).
\]

Return to $X$. Draw an arc from $j$ to $k$ if $j$ prefers $X_k$
to $X_j$ in the order with ties broken. A cycle would give a better
matching of the same list by rotating the bundles. Hence some source
has a directed path to $i$, possibly of length zero. If this source
holds a singleton in $H$, no agent strictly envies it, giving the
second outcome of Lemma~\ref{lem:seven}. Otherwise the source holds
an edge. Along the path give each agent except $i$ the next agent's
bundle, and give $i$ the pair $T\setminus\{g\}$. Only the source
edge disappears. At least one of $x,y$ remains, and overlaps with
the new pair are allowed. Every agent on the path moves up in her
ranking, contradicting the choice of the list.

\paragraph{The replacement rule.}
Say that $y$ \emph{wins} the comparison with $x$ if the optimum has
the form $(y,p,q)$. Compare any feasible matching containing $x$ on
the left with the best matching of $(y,p,q)$ on the right. A path
from a copy of $x$ must end at an excess right entry, since every
agent is matched on the right. Exchanging entries inserts $x$ on
the right and removes one of $y,p,q$. The new right list is among
the allowed forms but differs from the optimum. Even its best matching
ranks below the original right matching. Thus the exchange strictly
improves the left matching on the same agents. Two consequences follow.
\begin{itemize}
\item One copy of $x$ in the left matching is replaced by $y$ or by
an edge in $T$. If $y$ already occurs on the left, the right copy of
$y$ was identified with a left copy, so the replacement lies in $T$.
\item For \emph{any} partners $x,y$, there is a feasible two-entry
list entirely in $O\setminus(x\cup y)$. Delete the winning edge
from the optimal list to obtain $(p,q)$.
\end{itemize}

Among extendible edges, call an edge \emph{losing} if it loses to
some partner and \emph{unbeaten} if it wins against every partner.

\begin{lemma}\label{lem:live}
Every unbeaten edge contains $h_i$ for all $i\in C$.
For any partners $x,y$, every feasible edge in $O\setminus(x\cup y)$
is extendible.
\end{lemma}
\begin{proof}
\emph{Favorites of unmatched agents.}
Let $y$ be unbeaten. Suppose a matching of $(y)$ leaves $i\in C$
unmatched with $h_i\notin y$. Compare a disjoint triple containing
$y$ on the left with this matching on the right. The two excess left
entries are partners of $y$, and there is no excess right entry.
The two paths therefore end at the two unmatched agents. Use the
path ending at the agent other than $i$ to add a partner of $y$.

We can now choose the best matching of $(y,x)$ over all partners $x$
of $y$ and all matchings leaving $i$ unmatched. Since $y$ wins against
$x$, the replacement rule improves this matching to one of $(y,d)$
with $d\subseteq O\setminus(x\cup y)$ and $i$ still unmatched.
We claim that $d$ is also a partner of $y$.
\begin{itemize}
\item If $h_i\in d$, give $d$ to $i$ in the matching of $(y,x)$.
This yields the feasible disjoint triple $(y,x,d)$.
\item Otherwise $h_i\notin y\cup d$. In the matching of $(y,d)$
give $i$ a pair containing $h_i$ among the three goods outside
$y\cup d$. This too gives a disjoint triple.
\end{itemize}
In either case $(y,d)$ contradicts the optimality of $(y,x)$.

Reassign singletons in $(y)$ as in Section~\ref{app:matchings} to leave
two members of $C$ unmatched. Both have their favorites in $y$.
Transfer $y$ to one of them. Reassign singletons again, leaving the
other two members of $C$ unmatched. Thus $y$ contains all three favorites.

\emph{Substituting one edge for another.}
Suppose $x,u$ are feasible but $(x,u)$ is infeasible. Then $(x,x)$
is infeasible, since augmenting $(u)$ from $(x,x)$ could only add
$x$. Likewise $(u,u)$ is infeasible. Moreover, for any edge $d$,
\[
         (x,d)\text{ is feasible}\quad\Longleftrightarrow\quad
         (u,d)\text{ is feasible}.
\]
Indeed, augmenting $(u)$ from $(x,d)$ must add $d$, and the converse
follows by symmetry.

\emph{An intersection property.}
Suppose $u$ is feasible, is not extendible, and $(u,u)$ is infeasible.
Define
\[
 D(u)=\{d\subseteq O\setminus u : |d|=2,\ (u,d)\text{ is feasible}\}.
\]
Take $d\in D(u)$ and leave an agent $i\in C$ unmatched in $(u,d)$.
If $h_i\in u$, we could append another copy of $u$. If $h_i\notin
u\cup d$, we could append a disjoint edge through $h_i$, making $u$
extendible. Thus $h_i\in d$ and $(u,d,d)$ is feasible. For any other
$e\in D(u)$, augment $(u,e)$ from $(u,d,d)$. The only possible
addition is $d$, so $(u,e,d)$ is feasible. If $d\cap e=\varnothing$, these three
edges would be disjoint, making $u$ extendible. We have proved
\[
                     d,e\in D(u)\quad\Longrightarrow\quad
                     d\cap e\ne\varnothing .
\]

\emph{Extending an edge disjoint from two partners.}
Take a feasible disjoint triple $(x,y,t)$ with remaining good $g$.
Suppose some feasible edge $u\subseteq t\cup\{g\}$ is not extendible.
In $(x,y)$ leave an agent of $C$ unmatched. Her favorite lies outside
$u$, since otherwise she could take $u$. Interchange $x,y$ if needed
so that her favorite also lies outside $x$. She can therefore take
an edge $p$ in $O\setminus(x\cup u)$ containing her favorite.
If $(x,u)$ were feasible, augmenting it from $(x,y,p)$ would give
either $(x,u,y)$ or $(x,u,p)$. Both are disjoint triples. Thus
$(x,u)$ is infeasible, and both the substitution and intersection
properties above apply.

Now leave an agent of $C$ unmatched in $(x,t)$ and write $h$ for her
favorite. We have $h\notin u$, since appending $u$ and deleting $t$
would give $(x,u)$. For each $a\in O\setminus(u\cup\{h\})$ we have
the following sequence of feasible lists,
\[
       (x,t)\ \longrightarrow\ (x,t,ha)
       \longrightarrow\ (x,ha)\ \longrightarrow\ (u,ha),
\]
by addition, deletion and substitution. Thus $D(u)$ contains all four
edges through $h$ on the five vertices outside $u$. An edge avoiding
$h$ can meet at most two of these four edges. Since members of $D(u)$
intersect pairwise, each contains $h$. In particular $h\in y$, because
substitution in $(x,y)$ shows $y\in D(u)$.

We may now append $hg$ to $(x,t)$ to obtain a disjoint triple.
The partners $t,hg$ satisfy $u\cup\{h\}\subseteq t\cup\{h,g\}$.
By the replacement rule there is a feasible two-entry list on the
three vertices outside $t\cup\{h,g\}$. Augmenting $(u)$ from that
list gives an edge in $D(u)$ avoiding $h$, a contradiction.
\end{proof}

\Needspace{16\baselineskip}
\subsection{Three selected edges and a common favorite}

We use the replacement rule from Section~\ref{app:replacement} to
show that the three agents in $C$ share a favorite good. Choose a
feasible list $L$ of losing edges, first maximizing its length and
then its rank, as in~\cite[Sections~4--5]{CWW}. Its entries are the \emph{selected} edges. At least
one edge is selected, since (i) gives partners to compare. We call
an unbeaten partner of an edge a \emph{mark} of that edge.

\paragraph{Every selected edge has a mark.}
Let $x$ be selected and let $y$ win against $x$. Apply the replacement
rule to the best matching of $L$. The incoming edge is either $y$ or
an edge disjoint from $x\cup y$. In the first case it is extendible
by definition, and in the second by Lemma~\ref{lem:live}. It must be
unbeaten, since another losing edge would give a better list of the
same length using only losing edges. If the incoming edge is $y$,
then $y$ marks $x$. Otherwise it marks both $x$ and $y$. Indeed,
leave an agent of $C$ unmatched in $(x,y)$ and give her the incoming
edge. This is feasible by Lemma~\ref{lem:live}, since the edge contains
her favorite, and the three edges are disjoint.

\paragraph{A mark excludes just one selected entry.}
Fix a mark $s$ of a selected edge. Optimize again, allowing all losing
edges and requiring exactly one copy of $s$. Any sublist of $L$ with
at most two entries can be extended by $s$. Use (ii) to leave an
agent in $C$ unmatched and apply Lemma~\ref{lem:live} as above.
Conversely, deleting $s$ from any candidate leaves at most $|L|$
losing edges. Thus the new optimum contains precisely
\[
           \min\{|L|,2\}\quad\text{losing edges, counted with multiplicity}.
\]
The allowed set of losing edges is unchanged. By the last argument in
Section~\ref{app:matchings}, these entries form a sublist of $L$.

No edge marked by $s$ can remain. If one did, the replacement rule
would improve the matching, replacing that edge by an edge disjoint
from it and from $s$. The replacement is extendible by
Lemma~\ref{lem:live}. It cannot be unbeaten because two unbeaten
edges both contain the favorite of each $i\in C$. The replacement
is therefore a losing edge, so this improvement is allowed, a
contradiction.

Since at least one selected entry must disappear, $|L|=3$ and exactly
one entry disappears. Thus no two selected entries share a mark.
This also excludes repeated entries in $L$.

\paragraph{A common favorite.}
Choose one mark for each of the three selected edges. These three
distinct marks each contain all the $h_i$ for $i\in C$. If two of
the $h_i$ were distinct, they would determine a unique pair. Hence
there is a good $\omega$ with
\[
                    h_i=\omega\qquad (i\in C).
\]
Every selected edge avoids $\omega$ because it is disjoint from its
mark. If two selected edges were disjoint, match them together, leave
an agent in $C$ unmatched and give her a disjoint edge containing
$\omega$. Thus the two selections would be partners. Compare them
and replace the losing one in $L$ as above. The incoming edge must
be unbeaten, so it cannot be the other selected edge, which itself
loses some comparison. The incoming edge would therefore mark both
selections, a contradiction. The three selected edges intersect
pairwise.

\Needspace{14\baselineskip}
\subsection{Partitions determined by the marks}

We now encode compatibility by colors. Two feasible edges have the
same \emph{color} if they are identical or cannot occur together in
a feasible two-entry list. This is an equivalence relation by
substitution in the proof of Lemma~\ref{lem:live}. Indeed, if
$(x,y)$ and $(y,z)$ are infeasible, a feasible $(x,z)$ would yield
a feasible $(y,z)$. In a color class with at least two distinct
edges no edge can be repeated in a feasible list. The three selected
edges have different colors because they occur together.

Consider two sets of allowed edges, both containing distinct edges
$a,b$ of the same color. The first optimum cannot use $a$ while the
second uses $b$. Indeed, start from the set $\{a,b\}$ and enlarge
it to each of the two sets separately. Neither multiplicity can
increase, even if each enlargement also requires one additional
edge outside its set. Thus the optimum for $\{a,b\}$ would have to
use both $a$ and $b$, which is impossible.

Set $V=O\setminus\{\omega\}$. Each chosen mark $s$ is an edge
$\omega z$. We identify it with the vertex $z$ of $V$. There are
three distinct marked vertices, each outside the edge it marks.

\paragraph{Testing for partners.}
Take a feasible edge $p\subseteq V\setminus\{z\}$. The following two conditions are equivalent.
\begin{itemize}[nosep]
\item $p$ is a partner of $s=\omega z$.
\item $V\setminus(\{z\}\cup p)$ contains a feasible edge of a different
color from $p$.
\end{itemize}
For necessity, delete $s$ from a feasible disjoint
triple containing $p,s$. For sufficiency, the two edges of different
colors can be matched together. Leave an agent of $C$ unmatched
and assign $s$ to that agent, who values $\omega$ at her threshold.

\begin{lemma}[Partitions at a mark]\label{lem:cuts}
For each mark $z$ of a selected edge $e$, there are two partitions
of $V$ into triples with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item In each partition, all feasible edges lying within either
triple have the same color. The two partition colors and the color
of $e$ are pairwise distinct.
\item In each partition, the two vertices sharing a triple with $z$
form a feasible edge. The other triple contains a feasible unselected
edge.
\end{enumerate}
\end{lemma}
\begin{proof}
Require $s=\omega z$ and allow its partners as optional entries.
A feasible disjoint triple containing $s$ exists, so the optimum is
$(s,p_1,p_2)$. For each $j=1,2$, start from the same optimal matching.
Since $s$ wins against $p_j$, replace $p_j$ by an edge $b_j$
disjoint from both $s$ and $p_j$. By Lemma~\ref{lem:live} the new
edge is extendible. It cannot be a partner of $s$, since the
replacement would then be an allowed improvement. The two partitions
we seek are
\[
       P_j=\{z\}\cup b_j,\qquad Q_j=V\setminus P_j
       \qquad(j=1,2).
\]

\emph{The color on $Q_j$.}
Since $b_j$ is not a partner of $s$, the partner test implies that
every feasible edge in $Q_j$, including $p_j$, has the color of $b_j$.
The disjoint edges $b_j,p_j$ are distinct, so this color class does
not allow even a repeated edge. Since $p_1,p_2$ occur together,
their colors differ.

\emph{Excluding the color of $e$.}
Allow $b_j$ in addition to the partners of $s$, still requiring $s$.
The new optimum must use $b_j$, since replacing $p_j$ by $b_j$ already
improves the old optimum. Compare this problem with the one defining
$L$. Both allow $e$ and $b_j$ as optional edges. Indeed, $e$ is a
selected partner of $s$, and $b_j$ is extendible but misses $\omega$,
so it is losing. They are distinct because $b_j$ is not a partner
of $s$. The two optima use $b_j$ and $e$, respectively. The observation
above about the two sets of allowed edges shows that their colors differ.
In particular $p_j\ne e$. Since $s$ marks only one selected edge,
its partner $p_j$ is unselected.

\emph{The color on $P_j$.}
Suppose a feasible edge $d$ in $P_j$ has a different color from
$p_j$. Match $d,p_j$ together and give an unmatched agent of $C$
the edge $\omega v$, where $\{v\}=P_j\setminus d$. This gives a
disjoint triple. The partners $d,\omega v$ leave precisely $Q_j$
unused. By the replacement rule $Q_j$ must support a feasible
two-entry list. But all feasible edges in $Q_j$ have one color,
and this color class forbids repetitions. This proves (i). Finally,
$b_j$ in $P_j$ and the unselected $p_j$ in $Q_j$ give (ii).
\end{proof}

\Needspace{20\baselineskip}
\subsection{The contradiction on six vertices}

It remains to show that the three pairwise intersecting selected edges
and their distinct marks cannot satisfy Lemma~\ref{lem:cuts}.
We give the coloring argument of~\cite[Section~6]{CWW} in full.
Write $abc\mid def$ for a partition into triples.
In the triple containing a mark $z$, call the edge joining the other
two vertices the edge opposite $z$.

\paragraph{Three partition colors.}
At a mark $z$, the feasible edge opposite $z$ in the first partition
crosses the second partition because the colors differ. Exactly one
endpoint, say $r$, lies in the triple containing $z$ in the second
partition. Label the remaining vertices so that the partitions are
\[
                    zra\mid bst,\qquad zrb\mid ast.
\]
The edges crossing both partitions are $ab,zs,zt,rs,rt$. They form
a four-cycle and an isolated edge, so no three intersect pairwise.
Consequently some selected edge lies within a triple of one of the
two partitions and has that partition's color. At its own mark the
two partition colors are different from each other and from the
color of this selected edge. This gives a third partition color.

\paragraph{A forced triangle.}
The feasible edges $ra,rb$ have the first two colors, so any partition
of the third color separates $r$ from both $a$ and $b$. If $z$ is
with $a,b$, then $s,t$ are together in all three partitions. Otherwise
$z,r$ are together in all three. Call this common pair $xy$. The three
partitions are distinct because their colors differ and each has a
feasible internal edge. Label the third vertices of the triples
containing $xy$ by $1,2,3$, and label the last vertex $f$. Number
the colors in the order of the following partitions.
\[
             xy1\mid f23,\qquad xy2\mid f13,\qquad xy3\mid f12.
\]
The pair $xy$ occurs inside all three partitions, and each $fi$
inside two. Hence none of these four pairs is feasible. For
$\{i,j,k\}=\{1,2,3\}$ both triples in $xyi\mid fjk$ must contain
a feasible edge. It follows that $jk$ is feasible of color $i$ and
at least one of $xi,yi$ is feasible. Each feasible one has color $i$
(Figure~\ref{fig:triangle}).
\begin{figure}[htbp]
\centering
\definecolor{cutone}{HTML}{116E75}
\definecolor{cuttwo}{HTML}{A1492C}
\definecolor{cutthree}{HTML}{4A50A1}
\begin{tikzpicture}[x=1cm,y=1cm,
 point/.style={circle,fill=white,draw=ink!55,inner sep=0pt,minimum size=5.4mm,font=\small}]
\foreach \i/\j/\k/\col/\shift in {1/2/3/cutone/0,2/1/3/cuttwo/5.15,3/1/2/cutthree/10.30}{
 \begin{scope}[xshift=\shift cm]
  \node[font=\small\bfseries,text=\col] at (0,1.85) {Color \i};
  \foreach \x in {-1.12,1.12}{
    \draw[draw=\col!32,fill=\col!4,rounded corners=5pt] (\x-.99,-.43) rectangle (\x+.99,1.51);
  }
  \draw[thick,densely dashed,\col] (-1.70,0)--(-1.12,1.04)--(-.54,0);
  \draw[line width=1.65pt,\col] (.54,0)--(1.70,0);
  \node[point] at (-1.12,1.04){$\i$};
  \node[point] at (-1.70,0){$x$};
  \node[point] at (-.54,0){$y$};
  \node[point] at (1.12,1.04){$f$};
  \node[point] at (.54,0){$\j$};
  \node[point] at (1.70,0){$\k$};
 \end{scope}
}
\end{tikzpicture}
\caption{Each panel shows only edges within its two triples.
In each panel the solid edge and at least one of the two dashed edges
are feasible. The three solid edges $23,13,12$ form a triangle.}\label{fig:triangle}
\end{figure}

\paragraph{Locating the marks.}
Every partition at a mark splits the triangle $123$, whose edges
have three different colors. Suppose $j,k$ lie together. Their edge
$jk$ has color $i$, so it is the only feasible edge in their triple.
Indeed, $f$ has no triangle neighbor, and an edge joining $x$ or $y$
to $j$ or $k$ would have color $j$ or $k$. Neither $j$ nor $k$ can
be the mark, since the edge opposite the mark must be feasible.
A mark at any triangle vertex $i$ would therefore separate $i$ from
$j,k$ in both its partitions, forcing both to have color $i$.
This is impossible. Thus the three marks are $x,y,f$.

\Needspace{23\baselineskip}
\paragraph{The marks at $x$ and $y$ force the same selection.}
Some triangle edge must be selected. Otherwise the selections lie
in the bipartite graph with parts $\{x,y\}$ and $\{1,2,3,f\}$.
Three distinct pairwise intersecting edges in a bipartite graph
share a vertex, since the alternative is a triangle. Only $x$ or
$y$ could have three neighbors. Yet each marks a selected edge
avoiding itself. Relabel so that $23$ is selected.

Each triangle vertex has a neighbor in $\{x,y\}$, so one of $x,y$,
say $x$, has at least two triangle neighbors. In either partition at
$x$, putting $x$ with two triangle vertices would place it with at
least one neighbor, although the only feasible edge in that triple
would be the triangle edge. Hence $x$ lies with exactly one triangle
vertex $i$. The edge opposite $x$ must be $yi$, since $fi$ is
infeasible. The two different partition colors at $x$ force two
different choices of $i$. Thus $y$ also has at least two triangle
neighbors, and the same reasoning applies at $y$.

For each of $x$ and $y$, the triple opposite the mark contains just
one feasible edge, a triangle edge. By part (ii) of Lemma~\ref{lem:cuts},
this edge is unselected. Since $23$ is selected, this excludes color $1$.
Both marks therefore have partition colors $2$ and $3$. By part (i)
of Lemma~\ref{lem:cuts}, neither can mark an edge of color $2$ or $3$.

Every feasible edge meeting $23$ appears below in the column of its
color. The pairs $f2$ and $f3$ are absent because they are infeasible.
\[
\begin{array}{@{}ccc@{}}
\toprule
 \text{Color }1 & \text{Color }2 & \text{Color }3\\
\midrule
 23 & 13,\ x2,\ y2 & 12,\ x3,\ y3\\
\bottomrule
\end{array}
\]
Every selected edge meets $23$. The only possibility for both $x$
and $y$ is therefore to mark $23$, contradicting our choice of one
mark per selected edge.

This proves that one of the two outcomes of Lemma~\ref{lem:seven}
holds. In the second outcome, let $g$ be the remaining good and
$\{h\}$ the unenvied singleton. For every agent $i$ in the partial
allocation $X$,
\[
       v_i(X_i)\ge v_i(h),\qquad
       v_i(X_i)\ge\tau_i\ge q_i\ge v_i(g).
\]
These are exactly the two comparisons required after a deletion
from $\{h,g\}$. Giving $g$ to the holder of $h$ weakly increases
her utility and preserves all other comparisons. \hfill$\square$

\clearpage
\phantomsection{}

\end{document}